%% file: main.tex
\documentclass[11pt,letterpaper]{article}
\usepackage[hmargin=72bp,vmargin=72bp]{geometry}
\usepackage{amsmath,amsthm}
\makeatletter
\providecommand{\IfClassLoadedTF}{\@ifclassloaded}
\makeatother
\IfFileExists{latexml.sty}{\usepackage{latexml}}{\newif\iflatexml}
\iflatexml\else%

\newtheoremstyle{statementstyle}{0pt}{0pt}{\normalfont}{}{}{}{\newline}{%
\Heading{\thmname{#1}\thmnumber{~#2}}{\thmnote{#3}}}
\NewCommandCopy{\Declare}{\newtheorem}
\RenewDocumentCommand{\newtheorem}{s m}{%
  \theoremstyle{statementstyle}
  \AddToHook{env/#2/before}{
  \begin{statementframe}}
    \AddToHook{env/#2/after}{
  \end{statementframe}}
  \IfBooleanTF{#1}{\Declare*{#2}}{\Declare{#2}}%
}
\fi
\input{metadata}
\input{preamble}
\newcommand{\CorrespondingAuthor}{\href{mailto:\PaperEmail}{\PaperAuthor}}
\iflatexml\else%
\usepackage{fix-cm}
\usepackage[T1]{fontenc}
\usepackage{tgpagella}
\usepackage[scale=0.94]{FiraSans}
\usepackage[scale=0.94]{FiraMono}
\usepackage{libertinust1math}
\usepackage[stretch=35]{microtype}
\usepackage{ragged2e}
\newcommand{\HeadingEmphasis}{\sffamily\bfseries}
\AddToHook{begindocument/end}{%
  \fontdimen3\font=1.5\fontdimen3
  \fontdimen4\font=1.5\fontdimen4
}
\AtBeginDocument{%
  \let\Normal\normalsize
  \renewcommand{\normalsize}{\Normal\fontsize{12bp}{16bp}\selectfont}
  \normalsize
  \justifying{}
  \setlength{\emergencystretch}{2em}
  \setlength{\parindent}{15bp}
}

\usepackage{mdframed}
\newlength{\RuleWidth}
\newlength{\StatementInset}
\newcounter{statementnumber}[section]
\renewcommand{\thestatementnumber}{\thesection.\arabic{statementnumber}}
\makeatletter
\newcommand{\AfterHeading}{\@afterindentfalse\@afterheading}
\makeatother
\newmdenv[
  leftline=true,rightline=false,topline=false,bottomline=false,
  linecolor=accent,linewidth=\RuleWidth,
  innerleftmargin=\dimexpr\StatementInset-\RuleWidth\relax,
  innerrightmargin=0pt,innertopmargin=0pt,innerbottommargin=0pt,
  skipabove=12bp,skipbelow=12bp
]{statementframe}
\newcommand{\Heading}[2]{%
  {\sffamily\fontsize{14bp}{20bp}\selectfont
    {\bfseries\color{accent}#1}\hspace{9.1bp}%
  \HeadingEmphasis{}#2}%
}

\renewenvironment{proof}[1][\proofname]{%
  \par\addvspace{12bp}
  \pushQED{\qed}%
  \noindent{\sffamily\bfseries\color{accent}#1.}\par\nobreak%
  \AfterHeading%
}{%
  \popQED\par\addvspace{12bp}
}
\newenvironment{statementblock}[3]{%
  \begin{statementframe}
    \refstepcounter{statementnumber}\label{thm:#2}
    \noindent\hypertarget{result:#2}{}%
    \bookmark[rellevel=1,keeplevel,dest=result:#2]
    {#1 \thestatementnumber\space #3}%
    \Heading{#1~\thestatementnumber}{#3}\par
    \nobreak\vspace{4bp}%
    \AfterHeading%
  }{%
  \end{statementframe}%
}

\newenvironment{namedproof}[3]{%
  \par\addvspace{12bp}
  \pushQED{\qed}
  \noindent\hypertarget{proof:#2}{}\label{proof:#2}%
  {\sffamily\bfseries\hyperlink{result:#2}{#3 of
  #1~\ref*{thm:#2}}.}\par\nobreak%
  \AfterHeading%
}{%
  \popQED\par\addvspace{12bp}
}

\usepackage{xcolor,titlesec,fancyhdr}
\usepackage{tikz}
\usepackage{caption}
\usepackage{xurl}
\usepackage{hyperref}
\usepackage{bookmark}
\definecolor{accent}{HTML}{00605A}
\definecolor{secondaryink}{HTML}{525252}
\definecolor{ink}{HTML}{171717}
\newcommand{\TableLayout}{\centering\captionsetup{position=top}}
\AddToHook{env/table/begin}{\TableLayout}
\AddToHook{env/table*/begin}{\TableLayout}
\AddToHook{env/thebibliography/begin}{\interlinepenalty=10000\relax}
\IfPackageLoadedTF{longtable}{%
  \usepackage{booktabs,colortbl}
  \AddToHook{env/longtable/begin}{\captionsetup{position=top}}
  \setlength{\LTcapwidth}{\textwidth}
  \newenvironment{numericaltable}[3]{%
    \fontsize{10bp}{14bp}\selectfont
    \setlength{\tabcolsep}{0.5em}
    \begin{longtable}[c]{#1}%
      \TableHead{#2}{#3}%
    }{%
    \end{longtable}%
  }
  \newcommand{\TableHead}[2]{%
    \caption{#1}\\
    \toprule
    \rowcolor{accent!8}#2\\
    \midrule
    \endfirsthead%
    \caption[]{#1 (continued)}\\
    \toprule
    \rowcolor{accent!8}#2\\
    \midrule
    \endhead%
    \bottomrule
    \endfoot%
  }
}{}
\hypersetup{pdftitle={\PaperTitle},pdfauthor={\PaperAuthor},
  pdfdisplaydoctitle=true,pdflang=en-US,colorlinks,allcolors=accent,
bookmarksnumbered=true}
\newcommand{\Running}{%
  \ifnum\PreviousTotalPages<8\relax\else
  \ifnum\value{page}>1\relax
  {\sffamily\fontsize{10bp}{14bp}\selectfont\color{secondaryink}%
    \sbox{0}{\FirstMark{2e-left}}%
  \ifdim\wd0>\linewidth\relax Section~\thesection\else\usebox{0}\fi}%
  \fi
  \fi
}
\let\FootnoteSize\footnotesize
\renewcommand{\footnotesize}{\FootnoteSize\fontsize{10bp}{14bp}\selectfont}
\renewcommand{\footnoterule}{%
  \kern-8bp
  {\color{secondaryink}\hrule width 72bp height 0.5bp}%
  \kern\dimexpr8bp-0.5bp\relax
}
\titlespacing*{\section}{0pt}{20bp}{8bp}
\titlespacing*{\subsection}{0pt}{20bp}{8bp}
\titlespacing*{\subsubsection}{0pt}{20bp}{8bp}

\titleformat{\section}
{\sffamily\fontsize{16bp}{20bp}\selectfont\bfseries\raggedright}
{\color{accent}\thesection}{10.4bp}{}
\titleformat{\subsection}
{\sffamily\fontsize{14bp}{20bp}\selectfont\bfseries\raggedright}
{\thesubsection}{9.1bp}{}
\titleformat{\subsubsection}
{\sffamily\fontsize{12bp}{16bp}\selectfont\bfseries\raggedright}
{\thesubsubsection}{7.8bp}{}
\newcommand{\Leaf}{%
  \pgfpathmoveto{\pgfpointxy{0.02}{0.02}}
  \pgfpathquadraticcurveto{\pgfpointxy{0.98}{0.02}}{\pgfpointxy{0.98}{0.98}}
  \pgfpathquadraticcurveto{\pgfpointxy{0.02}{0.98}}{\pgfpointxy{0.02}{0.02}}
  \pgfusepath{fill}
}
\newcommand{\Corner}{%
  \begin{tikzpicture}[x=0.2\Side,y=-0.2\Side]
    \foreach \i in {0,...,4}{
      \foreach \j in {0,...,4}{
        \ifnum\numexpr\i+\j\relax<5
        \pgfmathtruncatemacro{\tone}{100-13*(\i+\j)}
        \begin{scope}[shift={(-1-\i,\j)},
          rotate around={90*(\i+\j):(0.5,0.5)},color=accent!\tone]
          \Leaf
        \end{scope}
        \fi
      }
    }
  \end{tikzpicture}%
}
\newlength{\Side}
\newlength{\Bloom}
\newcommand{\Divider}{%
  \noindent\makebox[\linewidth][s]{%
    \color{accent}\leaders\hrule height 0.75bp\hfill
    \kern8bp
    \raisebox{\dimexpr(0.75bp-\height)/2\relax}[0pt][0pt]{%
      \begin{tikzpicture}[x=0.35355\Bloom,y=0.35355\Bloom]
        \foreach \angle in {45,135,225,315}{
          \begin{scope}[rotate=\angle]
            \Leaf
          \end{scope}
        }
      \end{tikzpicture}%
    }%
    \kern8bp
    \leaders\hrule height 0.75bp\hfill
  }\par
}
\newcommand{\Byline}[2]{%
  \par\addvspace{20bp}
  {\fontsize{13bp}{20bp}\selectfont
  {\color{accent}\bfseries#1}, #2\par}
}
\renewcommand{\maketitle}{%
  \begingroup
  \sffamily\raggedright{}
  {\fontsize{12bp}{16bp}\selectfont\color{secondaryink}\PaperDate%
    \ifdim\Side>0pt\relax
    \hfill
    \raisebox{\dimexpr\fontcharht\font`0-\height\relax}[0pt][0pt]{%
    \Corner}%
    \fi
  \par}
  \addvspace{8bp}
  {\fontsize{22bp}{28bp}\selectfont\bfseries
    \ifdim\Side>0pt\relax
    \addtolength{\linewidth}{-\dimexpr\Side+8bp\relax}
    \setlength{\hsize}{\linewidth}
    \fi
    \setlength{\rightskip}{0pt plus \linewidth}
    \setlength{\parfillskip}{0pt}
  \PaperTitle\par}
  \Byline{\CorrespondingAuthor}
  {\PaperDepartment, \PaperUniversity}
  \endgroup
}
\renewenvironment{abstract}{%
  \par\addvspace{20bp}
  \pdfbookmark[1]{\abstractname}{abstract}
  \noindent{\sffamily
    \fontsize{16bp}{20bp}\selectfont\bfseries
  \color{accent}\abstractname\par}
  \nobreak\vspace{4bp}
  \setlength{\parindent}{0pt}
  \setlength{\parskip}{8bp}
  \ignorespaces%
}{%
  \par\nobreak\vspace{12bp}
  \setlength{\parskip}{0pt}
  \nointerlineskip\Divider%
}
\fi
\iflatexml%
\usepackage{amssymb}
\usepackage{xcolor}
\definecolor{accent}{HTML}{00605A}

\newcommand{\TableHead}[2]{%
  \caption{#1}\\
  \toprule
  #2\\
  \midrule
  \endhead%
  \bottomrule
  \endlastfoot%
}
\usepackage{hyperref}
\title{\PaperTitle}
\author{\CorrespondingAuthor\\\PaperDepartment, \PaperUniversity}
\date{\PaperDate}

\theoremstyle{definition}

\newenvironment{statementblock}[3]{%
  \begin{#1}[#3]\label{thm:#2}%
    \def\End{
  \end{#1}}%
}{\End}

\fi
\begin{document}
\iflatexml\else%
\raggedbottom{}
\color{ink}
\fi

\maketitle
\begin{abstract}
  \input{abstract}
\end{abstract}

\input{manuscript}
\raggedright{}
\bibliographystyle{alphaurl}
\bibliography{references}
\end{document}

%% file: metadata.tex
\newcommand{\PaperTitle}{Two deletion thresholds for transversals in random Latin squares}
\newcommand{\PaperAuthor}{Karan Tandon}
\newcommand{\PaperDepartment}{Department of Computer Science}
\newcommand{\PaperUniversity}{Princeton University}
\newcommand{\PaperEmail}{kt4454@cs.princeton.edu}
\newcommand{\PaperDate}{2 January 2027}

%% file: preamble.tex
\providecommand{\tightlist}{\setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}

%% file: abstract.tex
How many cells can an adversary erase from each row, column and symbol of a uniformly random Latin square of order $n$ before no transversal remains? The sharp asymptotic threshold is $4n/9$. If the adversary must erase disjoint transversals, the threshold rises to $n/2$. Below this second threshold by any fixed positive fraction of $n$, every such packing extends to a decomposition. We obtain both thresholds for random Steiner systems and orthogonal arrays of strength $t$ and block size $t<k<2t$. Above the corresponding minimum surviving degree we also estimate the weighted number of perfect matchings within a factor $\exp(o(q))$, where $q$ is the size of a perfect matching.

%% file: manuscript.tex
\section{Two ways to erase cells}
A transversal meets every row, column and symbol exactly once.
Erasing a transversal therefore reduces all three sets of counts together.
This constraint changes both the threshold and what survives.
For a random Latin square, the two asymptotic guarantees are
\[
\begin{array}{lll}
\text{Deletions}&\text{Critical loss per line}&\text{Below threshold}\\
\hline
\text{Arbitrary cells}&4n/9&\text{A transversal remains}\\
\text{Disjoint transversals}&n/2&\text{The packing extends}
\end{array}
\]
Here a line is a row, column or symbol class. Both guarantees allow
any fixed positive slack as a fraction of $n$.

Hou and Zhang~\cite[Corollary~9.6]{resolution} allow a sufficiently small
constant fraction of regular deletions, including prescribed packings.
We determine the sharp fraction and exhibit an obstruction at half.
The proof verifies their deterministic resolution criterion for every
regular subgraph retaining a strict majority with fixed slack.

\input{sections/claim}

\subsection{Why the sparse case needs a separate argument}
We use Theorems~2.2 and~2.3 of~\cite{resolution} for resolutions and
Theorem~6.10 at the empty prefix to count full designs, with the models
verified in~\cite[Section~7]{resolution}. Conditioning independent blocks to form a
design need not preserve estimates from the independent model~\cite{dirac}.
To obtain the analogue of the dense entropy formula~\cite{entropy},
we thin the graph and restore exact regularity before counting resolutions.
Our local argument uses containers~\cite[Corollary~1.3]{containers}.
The space barrier uses the partite matching theorems
of~\cite[Theorem~1.5]{three} and~\cite[Theorem~1.1]{parts}.

\subsection{Moving one unit of degree}
For triples, read the following array twice. The rows use $x$ in the
corner and the columns use $y$. All other entries stay in place.
\[
\begin{array}{c|cc}
x\,/\,y & a & b\\ \hline
c & d & e\\
f & g & h
\end{array}
\qquad
\begin{aligned}
R  &= \{xab,cde,fgh\},\\
B' &= \{ycf,adg,beh\}.
\end{aligned}
\]
Here $xab$ denotes the block $\{x,a,b\}$. Replacing $R$ by $B'$
moves one unit of degree from $x$ to $y$ and leaves all eight
internal degrees unchanged. In a Latin square the entries represent
points from the row, column and symbol classes. Each triple uses all
three classes. The array describes how six blocks intersect.

An adversary could destroy a particular array by deleting one block.
We therefore need many ways to make the same transfer. The counting
argument finds the arrays, the packing argument limits how often
each block is used, and the rounding argument uses the resulting
transfers to restore exact regularity.

\input{sections/proof}

\section*{Contributions and review}
The author directed the research and contributed ideas that shaped the proof strategy.
OpenAI agents developed the arguments, checked them against prior work and drafted the manuscript.
Independent human review and formal verification are pending.

%% file: sections/claim.tex
Fix integers \(2\le t<k<2t\). Let \(\mathcal D\) be one of two uniformly random labeled designs.

\begin{itemize}
\tightlist
\item
  A Steiner system \(S(t,k,kq)\) partitions the \(t\)-sets of \(kq\) points into complete \(t\)-graphs on blocks of size \(k\). Take admissible orders, so the usual divisibility conditions hold.
\item
  An orthogonal array of index one has \(k\) parts of \(q\) points and crossing blocks, one point per part. Each crossing \(t\)-set belongs to exactly one block. In the usual notation this is \(\operatorname{OA}(q^t,k,q,t)\). The case \((t,k)=(2,3)\) is a Latin square, with rows, columns and symbols as the parts.
\end{itemize}

Use one part for a Steiner system. Let \(D\) be the common point degree, \(\binom{kq-1}{t-1}/\binom{k-1}{t-1}\) or \(q^{t-1}\), respectively. There are \(N=qD\) blocks. A perfect matching consists of \(q\) disjoint blocks. A resolution partitions all blocks into such matchings. All logs are natural.

\begin{statementblock}{Theorem}{thresholds}{Two deletion thresholds}

Fix \(\epsilon>0\), the weight bounds below and any positive tolerance for each normalized counting error. With failure probability at most \(\exp(-\Omega(N))\) for those fixed parameters, the following hold simultaneously for all spanning subgraphs \(H\subseteq\mathcal D\).

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  If every point retains at least \((a_k+\epsilon)D\) incident blocks, where \(a_k=1-(1-1/k)^{k-1}\), then \(H\) contains \(\Omega(D)\) disjoint perfect matchings, meaning disjoint as sets of blocks. It satisfies the weighted count below.
\item
  If \(H\) is regular of degree \(d\ge(1/2+\epsilon)D\), then it has

  \[  \exp\{qd(\log d-k+o(1))\}\]

  unordered resolutions. In particular every prescribed packing of at most \((1/2-\epsilon)D\) perfect matchings extends to a resolution.
\end{enumerate}

\end{statementblock}

The two constants are sharp. The first obstruction works in every design. For the second there is, on the same high probability event, a regular subgraph of degree at least \((1/2-\epsilon)D\) with \textbf{no} perfect matching whose complement is resolvable. Thus the minimum size of a maximal packing is \((1/2+o(1))D\) in probability. The errors in the counting statements tend to zero in the displayed normalizations. For any fixed error tolerance the exceptional probability is exponentially small in \(N\).

For (1), give blocks arbitrary weights \(b_e\) bounded above and away from zero by fixed constants. Write \(\mathcal P(H)\) for the nonnegative vectors \(w\) on blocks with sum one at every point. Then, uniformly in these weights,

\[ \log\sum_{M\ \mathrm{perfect}}\prod_{e\in M}b_e
 =
 \max_{w\in\mathcal P(H)}\sum_{e\in H}w_e\log(b_e/w_e)
 -(k-1)q+o(q). \tag{1}\]

Use zero for the term at zero. In particular the unweighted count is at least \((c D)^q\) for a constant \(c>0\). We will also prove (1) for nearly regular graphs retaining a strict majority at every point, under the stronger regularity hypothesis specified below.

%% file: sections/proof.tex
\section{A counting principle for full designs}\label{sec:1}

Let \(\mathcal B\) be the \(B\) possible blocks, and put \(Q=\binom{k}{t}\). We use the following fact. For every deterministic function \(f\) on \(\mathcal B\), \(|f|\le1\), and each fixed \(\eta>0\),

\[ \Pr\left[\left|N^{-1}\sum_{e\in\mathcal D}f(e)
 -B^{-1}\sum_{e\in\mathcal B}f(e)\right|>\eta\right]
 \le \exp(-c_\eta N). \tag{2}\]

The constant is independent of \(f\).

Indeed order a random design uniformly. By the cited enumeration its ordered sample space has log size \(N(\log B-Q+o(1))\). Here each \(t\)-set has \(B/N\) possible owners. To bound any subfamily of unordered designs, order its members uniformly and expose the order. A prefix of length \(j\) leaves available only blocks all of whose \(t\)-sets are uncovered. Conditional on the whole unordered design, all but \(O(B/q)\) possible blocks have \(Q\) distinct owners of their \(t\)-sets. The exceptions share at least \(t+1\) points with some design block and there are \(O(Nq^{k-t-1})\) such blocks. For distinct owners the chance of availability is at most \((1-j/N)^Q\).

Give each candidate block weight \(\exp(\lambda f(e))\) with \(|\lambda|\le1\). The conditional entropy of a choice plus its expected log weight is at most the log available weight, by relative entropy. Jensen and the preceding estimate give an upper bound on the sum over the whole exposure of

\[ N\left(\log B-Q+\log\left(B^{-1}\sum_e e^{\lambda f(e)}\right)+o(1)\right).\]

Indeed the Riemann sum for the log of \((1-j/N)^Q+O(1/q)\) tends to \(-Q\), by truncation and integrability of \(\log x\). The errors are uniform. Take the subfamily on either side of the deviation, subtract its log weights and compare with the full count. Using \(\log\mathbb E e^{\lambda f}\le
\lambda\mathbb E f+\lambda^2/2\) and choosing the sign and size of \(\lambda\) proves (2).

In particular the distribution of an ordered random block is close on all products of point subsets to the product of uniform laws. In one part order the points of a block uniformly and allow independent sampling in the comparison, which costs \(O(1/q)\) for repeats. Apply (2) to the fraction of good orderings per block and take a union over \(\exp(O(q))\) products. Any fixed positive accuracy costs only \(\exp(-\Omega(N))\) in failure probability.

\section{Packing exchanges against arbitrary deletions}\label{sec:2}

A switch from \(x\) to \(y\) consists of two block-disjoint matchings \(R,B'\) covering the same points except for \(x\) in the first and \(y\) in the second. Call the two blocks through these points roots. The other blocks are the core. The other points are internal.

\begin{statementblock}{Lemma}{packing}{Packing exchanges}

With failure probability \(\exp(-\Omega(N))\), for every \(H\) retaining \((1/2+\epsilon)D\) or more blocks per point, every ordered pair of distinct points \(x,y\) of the same part has a family of at least \(c qD\) switches in \(H\). The switches have bounded size. Within this family each block is used as a core at most once, each root block at most \(Cq\) times, and each internal point at most \(CD\) times. Constants may depend on the fixed parameters.

\end{statementblock}

We prove a version also usable for the lower construction. Call a pair of points in the same part eligible if they belong to the same class of a specified partition within that part. The majority version uses one class per part. In the second version every part has two classes of sizes half its size up to \(o(q)\), marked and unmarked. Take as \(H\) \textbf{all} design blocks containing an even number of marks. Assume at every point each compatible even pattern occurs \((1+o(1))\) times its expected number for independent fair marks on the other \(k-1\) points of a block. In one part a pattern records the number marked. The conclusion holds for eligible pairs in this version too. All estimates below allow sufficiently small fixed tolerance in place of these \(o(1)\) terms.

\subsection{The simultaneous local test}\label{the-simultaneous-local-test}

For any fixed sufficiently small \(\beta>0\) and any fixed integer \(l\), with exponentially small failure probability, the following assertion holds in both versions. Delete any further \(\gamma N\) blocks or fewer from \(H\), with \(\gamma>0\) sufficiently small. In one class take disjoint sets \(U,V\) of at least \(\beta q\) points each. At least \(\xi q^2\) pairs in \(U\times V\) have \(l\) switches of \(k\) blocks per matching, with pairwise disjoint interiors across the \(l\) switches. Here \(\xi>0\) can depend on \(\beta,l\).

The switch used is a \(k\) by \(k\) grid of distinct points, splitting the top left entry into the two endpoints, one for its row and one for its column. Rows and columns give the two matchings. In the partite case assign parts by a cyclic Latin pattern with the endpoint part at top left. Use \(l\) copies with just the two endpoints shared.

First consider the \textbf{dense} set of possible blocks. In the majority version any collection of possible blocks with average normalized degrees above \(1/2+\epsilon/2\) on both \(U,V\) contains \(\Omega(q^v)\) labeled copies of this pattern with endpoints there, where \(v=2+l(k^2-1)\). To see this, use ordered \((k-1)\)-tuples in the other positions and measure the fractions of neighbors in \(U,V\). The mean of their product is at least the sum of the means minus one. Thus paired endpoints \((u,v')\) and \(k-1\) other points forming a block at \textbf{both} endpoints have positive density in a product of \(k\) spaces. A fixed complete partite blowup occurs with positive density. Indeed doubling any coordinate squares its conditional density before averaging, so Jensen suffices by iteration. Coincidences among the independent choices of individual points cost \(O(1/q)\). Use one pair at the split entry in all grids and single first coordinates of fresh pairs at the other positions of that same part. This embeds the pattern. In one part use the same cyclic assignment of abstract positions.

In the marked version restrict the other positions to one compatible pattern, fixing their order. For example use no other marks at an unmarked endpoint and one other mark at a marked endpoint. In one part average uniformly over the orderings of compatible positions. The dense test just requires normalized degrees above \(3/4\) on both sets relative to these possible blocks. The proof is identical. In either version removing copies at any specified \(\xi q^2\) endpoint pairs still leaves \(\Omega(q^v)\) copies for small enough \(\xi\).

Make a \(2kl\)-uniform hypergraph on the \(B\) possible blocks whose edges are these grid families except at the specified pairs. Distinct labeled copies give at most a constant multiplicity, which we discard. It has \(\Theta(q^v)\) edges by the dense test. A subcollection of \(j\ge2\) blocks of a copy uses strictly more than

\[ t+(k-t)j\]

points. Indeed, for \(a\) rows and \(b\) columns in one grid the excess over \((k-t)(a+b)\) is at least \(t(a+b)-ab\). This is at least \(t\) for one block and strictly greater for two or more, by minimizing \(ts-s^2/4\) on \(2\le s\le2k\) at the ends and using \(k<2t\). For several nonempty grids, delete the two shared endpoint positions from the count in each grid and then count their union once. The loss per grid from the preceding lower estimate is at most one because if both roots occur they did not intersect. With \(r\ge2\) nonempty grids the bound is at least \(r(t-1)+1>t\) if any root occurs, and \(rt\) otherwise.

Consequently the maximum \(j\)-codegree is \(O(q^{v-t-(k-t)j-1})\) for \(j\ge2\). Apply \href{https://arxiv.org/pdf/1611.01433\#page=5}{Saxton and Thomason, Corollary 1.3} with parameter \(\tau=q^{-(k-t)}/\log^2 q\), since the average degree is \(\Theta(q^{v-k})\). We obtain \(\exp(o(N))\) containers covering independent sets, each spanning fewer copies than the dense test guarantees. In each container at least one of the two required degree averages fails.

If the local assertion fails, forbid the endpoint pairs that worked. The surviving blocks form an independent set and are in one of these containers. But average incidence on \(U\) or \(V\) within the container in the random design must then exceed its dense prediction by a fixed positive fraction of \(N\) in total. Indeed before the extra deletions the normalized averages were at least \(1/2+\epsilon\) or \(1-o(1)\) respectively. In the second case count only the specified compatible pattern. Its full expected number per point is a fixed positive fraction of \(D\), up to \(o(D)\). Extra deletions lose at most \(k\gamma N\) incidences. Apply (2) to the number of relevant incidences per block divided by \(k\), set to zero off the container. Its exponential constant is independent of \(\xi\) and \(\gamma\) once small enough. There are \(\exp(O(q))\) markings and choices of sets, and at most \(\exp(O(\xi\log(1/\xi))q^2+O(\log q))\) choices of forbidden pairs for small \(\xi\). Take \(\xi\) small since \(N=\Omega(q^2)\). This proves the test uniformly.

\subsection{From sets of endpoints to prescribed endpoints}\label{from-sets-of-endpoints-to-prescribed-endpoints}

Fix a large constant \(l\), say \(100k^3\). Apply the test with a small constant \(\beta\). In each class join pairs passing the test. Fewer than \(\lceil\beta q\rceil\) points have degree below \(\rho q\) for some \(\rho>0\). Otherwise take these as one set and any disjoint set of the same size, contradicting the test for \(\rho\) small. Call the other points good. Apply the test a second time at size \(\rho q/4\), decreasing \(\gamma\) if necessary. Any two good points of the same class can now be joined by a path of length three avoiding any fixed bounded set of at most \(l/2\) other points. Choose disjoint subsets of their neighborhoods and use the second test between those sets. The middle edge only needs the second test, with its own constant. Realize the three links, avoiding the other path vertices and earlier interiors, by the disjoint choices for each pair. Concatenate by taking the first matching on every link against the second on every link. Intermediate points occur once on each side.

For prescribed eligible \(x,y\) pack switches greedily until \(cqD\) have been obtained. Forbid all previously used core blocks for the local tests, costing at most \(O_k(c)N\). Keep root blocks through \(x,y\) available separately, banning them from further root use after \(q\) uses. Stop using an internal point as soon as it has occurred \(D\) times. Only \(O_k(c)q\) points are thus stopped. Delete all their incident blocks and all blocks through \(x,y\) from the local tests. These losses fit \(\gamma N\) for small \(c\) and large \(q\).

Choose disjoint root blocks through \(x,y\), in the same compatible pattern in the marked case, whose other points are good and not stopped. Each root has \(\Omega(D)\) options before restrictions, at most \(cqD/q\) saturated blocks, and each forbidden partner costs \(O(D/q)\) by design pair degrees. Choose \(\beta\) small first. Pair up their other points within classes. Connect each such pair by the paths just constructed, avoiding all other designated and previously used points of this switch. The constant \(l\) allows these exclusions. In the first matching take the block at \(x\) and cover partners from the block at \(y\) by the paths. Reverse in the second. All core blocks are new. This proves the packing lemma.

\subsection{The resolution input}\label{the-resolution-input}

In the majority case for a regular \(H\), conditions (H1+), (H3) and (H4) of Hou and Zhang hold by the design degrees and the packing lemma. Indeed degrees on \(j\) points are \(O(\max(1,D/q^{j-1}))\) by counting containing \(t\)-sets. Here and below (H2) follows from the packing itself. Given target degrees \(z\) of equal means in the parts, realize their common mean \(\mu\) by constant block weight \(\mu/d\). In each part \(A\) realize the residual by averaging the signed switch vectors \(1_R-1_{B'}\) for every ordered pair \(x\ne y\) there with coefficient \((z_x-\mu)/|A|\) per pair, using the family average. The point image is correct by summing \(1_x-1_y\). Any given block has probability \(O(1/(qD))\) as core for each pair and \(O(1/D)\) as root for \(O(q)\) pairs. Hence this linear right inverse has infinity norm \(O(1/D)\) as required. This argument also applies to any regular graph of degree \(\Omega(D)\) retaining the packed families with changed fixed constants. Applying the cited theorems proves assertion 2.

\section{From resolutions to weighted counts}\label{sec:3}

Here is a deterministic implication. Let a \(k\)-graph of either profile satisfy the degree upper bounds in (H1+) at scale \(D\), with \(c_0q\le D\le q^L\), and have packed switches as above between every pair in each part. Suppose the optimizer in (1) has

\[ c_1/D\le w_e\le C_1/D\quad(e\in H).
 \tag{3}\]

Then (1) holds and there is a regular spanning subgraph of degree \(\Omega(D)\) with a resolution.

Let the maximum be \(h\). First order optimality at positive weights gives numbers \(u_v\) with

\[ \log(D w_e/b_e)=\sum_{v\in e}u_v,\qquad
 \sum_v u_v=q\log D-h.\]

Indeed the gradient annihilates the kernel of the point incidence matrix, and the constant term is also a sum of point values. Consequently every perfect matching has product of \(w_e\) equal to \(e^{-h}\) times its product of \(b_e\).

\subsection{Upper bound}\label{upper-bound}

For a graph with \(w_e\le C_1/D\) and every point sum one,

\[ \sum_M\prod_{e\in M}w_e\le \exp(-(k-1)q+o(q)).
 \tag{4}\]

Take a random perfect matching with probability proportional to that product, the empty family being immediate. Give the points independent uniform priorities and reveal their matching blocks in decreasing order. At a first exposure the entropy plus expected log weight costs at most the log of the sum of available weights. Summed over the exposure the left side of this inequality is the log partition function.

Fix the matching. Blocks sharing at least two points with any matching block have total weight \(O(q\max(1,D/q)/D)=O(1)\). Conditional on \(v\) having priority \(x\) and being first in its block, each other candidate outside these exceptional blocks needs \(k-1\) distinct other matching blocks entirely later. The exceptional weight incident to \(v\) averages \(O(1/q)\) over the vertices. Thus averaging log available weight by Jensen, first over the other priorities and then over vertices and matchings, gives at most

\[ kq\int_0^1 x^{k-1}
 \log(x^{k(k-1)}+O(1/q))\,dx=-(k-1)q+o(q).\]

The conditioning is used only to bound the available sum after the entropy inequality. This proves (4), hence the upper bound in (1).

\subsection{Rounding by switches}\label{rounding-by-switches}

Choose \(d=\lfloor \alpha D\rfloor\) with a sufficiently small positive constant \(\alpha\). Sample each block independently with probability \(p_e=dw_e\), bounded away from zero and one. With high probability all point degrees equal \(d+o(D)\) uniformly. Also for each ordered pair a constant fraction of its packed switches have all blocks present and a constant fraction have all first blocks present and all second blocks absent. Indeed each count has mean \(\Omega(qD)\). The influence bounds on changing one block sum to \(O(qD)\) and their maximum is \(O(q)\) by the packing. The bounded differences inequality gives failure probability \(\exp(-\Omega(D))\) per pair.

First adjust the total number of sampled blocks to \(qd\). This takes \(o(qD)\) changes, which can be made with \(o(D)\) changes at any point. Both sides have \(\Omega(qD)\) blocks. If the change count is at most \(\delta qD\) with \(\delta=o(1)\), avoid points after \(\lceil\sqrt\delta D\rceil\) changes, so only \(O(\sqrt\delta q)\) points are excluded. The same argument works separately within finitely many block types each having \(\Omega(qD)\) available on both sides.

Now transfer units of degree from surplus to deficit within each part. Use a switch with its first matching present and its second absent. There are \(o(qD)\) transfers and any point is required as an endpoint only \(o(D)\) times. Cap internal uses per point at \(o(D)\) as in the preceding square-root argument. The \(o(q)\) stopped points forbid \(o(qD)\) switches in any family by the internal load bound. Previously changed blocks spoil \(o(qD)\) choices as core, and changes at the two roots spoil \(o(D)O(q)=o(qD)\) as roots. Thus every transfer is possible. The same estimates leave \(\Omega(qD)\) fully present switches for every pair.

This gives a \(d\)-regular graph \(F\) differing from the original sample in \(o(qD)\) blocks, still satisfying all hypotheses of the resolution theorem. For the transfer step alone it is enough to have packed switches within subclasses, provided the target total in each subclass is already correct.

\subsection{Counting a short prefix}\label{counting-a-short-prefix}

In every resolution of \(F\), all but \(o(d)\) factors use \(o(q)\) blocks added during rounding, uniformly, by Markov. Call these factors good. We claim at least

\[ \exp\{q(\log d-(k-1)-o(1))\}
 \tag{5}\]

distinct good factors occur. Fix \(0<\zeta<1/2\), and in each resolution place \(s=\lfloor\zeta d\rfloor\) good factors first. Given their ordered list, bound the number of completions by successively choosing perfect matchings at remaining degrees \(j=d-s,\ldots,1\). Each choice has log count at most \(q(\log j-(k-1)+o(1))\) for \(j\ge\delta d\) by (4) with weights \(1/j\) and any fixed \(\delta>0\). For smaller \(j\) use \(j^q\) by branching on the first remaining point. Letting \(\delta\to0\) and using Stirling gives a log upper bound of

\[ q(d-s)(\log(d-s)-k)+o(qd).\]

Compare with \(qd(\log d-k)+o(qd)\) for all resolutions. Dividing the difference by \(s\) bounds the log number of good factors below by \(q(\log d-k+1-O(\zeta)-o(1))\). Let \(\zeta\to0\).

For any fixed perfect matching in \(H\) the probability that it lacks only \(o(q)\) blocks in the initial sample is at most \(\exp(o(q))\prod_{e\in M}p_e\), summing over possible missing positions and using the lower bound on \(p_e\). Take the deterministic \(o(q)\) tolerance given by the preceding high probability estimates. By (5) the expected number of such matchings is at least its displayed bound times \(1-o(1)\). Summing the probability upper bounds and using \(\prod_{e\in M}p_e=d^q e^{-h}\prod_{e\in M} b_e\) proves the other direction in (1).

\section{Why the optimizer is bounded}\label{sec:4}

For scores \(u\) on points write \(s_e=\sum_{v\in e}u_v\). In the partite case normalize by adding constants of sum zero to the parts until their means coincide. This leaves \(s_e\) and the total of \(u\) unchanged. We need constants \(c,\lambda>0\) such that

\[ \sum_v u_v\ge-\lambda\|u\|_1\quad\Longrightarrow\quad
 \sum_e(s_e)_+\ge c D\|u\|_1 . \tag{6}\]

Here the sums over blocks use \(H\).

Indeed minimize

\[ D^{-1}\sum_e b_e\exp(s_e)-\sum_v u_v\]

on the normalized space. Its value at zero is \(O(q)\). If the premise of (6) fails, the objective is at least \(\lambda\|u\|_1\). Otherwise \(\exp(s)\ge(s_+)^2/2\) and Cauchy-Schwarz give a lower bound \(\Omega(\|u\|_1^2/q)-\|u\|_1\). Thus the minimum exists with \(\|u\|_1=O(q)\). By invariance it is also unrestricted. The derivatives give a fractional perfect matching \(w_e=b_e\exp(s_e)/D\), optimal by concavity. At each point at least a constant fraction of its \(\Omega(D)\) incident blocks have every other score bounded in absolute value by a sufficiently large constant, by the pair degree bound and the norm estimate. The matching equation first bounds every \(u_v\) above, then bounds every \(u_v\) below using the upper bounds on the other scores. This gives (3).

\subsection{Almost regular majorities}\label{almost-regular-majorities}

For each fixed majority slack there is a \(\delta>0\) such that degrees within \(\delta D\) of a common value and minimum degree at least \((1/2+\epsilon)D\) suffice for (6). In fact, the same-part switch averages give

\[ \sum_A\sum_{x\in A}|u_x-\bar u_A|
 \le \sum_A |A|^{-1}\sum_{x,y\in A}|u_x-u_y|
 \le (C/D)\sum_e |s_e|.\]

Use the signed sum of scores along a switch for each difference, then the load estimate in the right inverse proof. Also \(\sum_e s_e=d\sum_v u_v+O(\delta D\|u\|_1)\) for common degree estimate \(d=\Theta(D)\). Since part means coincide, these estimates imply \(\|u\|_1\le(C'/D)\sum_e|s_e|\) for small \(\delta\). Under the premise of (6), the signed sum is at worst \(-O(\lambda+\delta)D\|u\|_1\). Take both constants small enough and add to the absolute sum.

\subsection{Arbitrary subgraphs above the space barrier}\label{arbitrary-subgraphs-above-the-space-barrier}

We prove (6) at minimum degree \((a_k+\epsilon)D\) whenever the design\textquotesingle s product discrepancy in (2) is sufficiently small. If false there would be a sequence with discrepancy tending to zero, \(\|u\|_1=q\), total at least \(-o(q)\) and \(\sum_{e\in H}(s_e)_+=o(qD)\). Pass to weak limits of the empirical score laws in each part, possible by the norm bound. Use \(k\) copies of the same law in one part.

There is no loss of positive first moment at infinity. For a point of score \(z\) sufficiently large and positive all but \(O(D/z)\) of its blocks have other scores of absolute value at most \(z/(2k)\) by the pair bound. Hence the sum of scores above a sufficiently large fixed cutoff is \(o(q)\), by charging at least \(z/2\) on \(\Omega(D)\) blocks per point. The limiting laws are integrable and the sum of their means is nonnegative, since only negative mass could have escaped.

Consider the law of the score tuple on a random design block, ordered as for (2). It converges weakly to the independent product by testing continuity rectangles. Restrict this measure to blocks of \(H\), without renormalizing, and pass to a weak limit. This submeasure is dominated by the product, supported on tuples with sum nonpositive by the vanishing positive cost, and each marginal dominates \(a_k+\epsilon\) times the corresponding law by minimum degree. Consequently at almost every value of each coordinate the probability over the other independent draws that the sum is nonpositive is at least \(a_k+\epsilon\).

If one law is nonconstant, transfer a sufficiently small positive amount of its probability from a lower interval to a higher one by reweighting, increasing the sum of means. This preserves absolute continuity and costs less than \(\epsilon/2\) in the conditional probability bounds by total variation. A strictly positive sum of means is impossible. Indeed sample \(m\) independent points per coordinate and take all crossing tuples of nonpositive sum. With high probability the empirical sum of means is positive and the minimum degree is at least \((a_k+\epsilon/3)m^{k-1}\). For the latter statement condition on each point in turn and use bounded differences on the other samples, each changing the normalized degree by at most \(1/m\). For large \(m\) the dense partite matching theorem of \href{https://arxiv.org/pdf/1103.5654\#page=3}{Lo and Markstrom, Theorem 1.5} for three parts and \href{https://arxiv.org/pdf/2609.37290\#page=3}{Han et al., Theorem 1.1} for more gives a perfect matching, contradicting the sign of the total.

Thus all laws are constant and their means sum to zero. No negative moment could have escaped either, since the limiting total is zero and the original totals normalized by \(q\) have nonnegative lower limit. Part means therefore agree in the limit, so all constants vanish. Convergence of absolute first moments contradicts \(\|u\|_1/q=1\). This proves (6) with fixed constants at some fixed positive discrepancy tolerance, as required. Since \(a_k>1/2\), the packing lemma and the preceding counting argument prove assertion 1.

\section{Sharpness under both kinds of deletion}\label{sec:5}

Mark points independently with probability \(1/k-\nu\) for a sufficiently small fixed \(\nu>0\). With high probability there are fewer than \(q\) marks. Keep the blocks containing a mark. Each unmarked point retains at least \((a_k-\epsilon)D\) blocks with high probability simultaneously. Indeed changing another mark affects only \(O(D/q)\) incident blocks, so bounded differences gives exponential concentration in \(q\) at fixed accuracy. No perfect matching is possible.

For regular sharpness use independent fair marks in every part, requiring an odd total, an event of probability one half. Fix a marking with all class sizes and even pattern counts as in the packing lemma. Such markings exist for every design by the same concentration with tolerance \(q^{-1/4}\). Keep only blocks with an even number of marks. All perfect matchings are excluded. We extract an exactly regular graph inside this one.

Choose even \(d\) with \(d/D=1/2-\nu+o(1)\) for \(0<\nu<\min(\epsilon,1/4)\). Sample even blocks independently at rate \(2d/D\). Degrees are \(d+o(D)\) and there are \(\Omega(qD)\) usable switches for each eligible pair as in the rounding argument. Adjust the block pattern counts to give total \(qd\) blocks and marked degree total \(d m_i\) in each part with \(m_i\) marked points. All adjustments can use just \(o(qD)\) additions or removals. Indeed initial errors are \(o(qD)\) and every compatible type has \(\Omega(qD)\) blocks both in and out of the sample. Adjust the total with the all-unmarked type. In one part trade it against blocks with two marks to correct the even discrepancy. In the partite case trades against the type marked at \(i,j\) add \(e_i+e_j\) to the vector of marked totals. These generate all integer vectors of even sum with linear cost, since differences give \(e_i-e_j\) and then \(2e_i\) is available. The required discrepancy has even sum since \(d\) is even.

Spread the adjustments and perform the within-class degree transfers as proved above. The resulting \(d\)-regular graph still has only even blocks. Its complement is regular of degree \(D-d>(1/2+\nu/2)D\), so apply assertion 2 at that slack. A resolution of the complement is the claimed maximal packing. In the Latin case this constructs an obstruction even when the forbidden cells must themselves split into transversals.

The proof gives no deterministic assertion for an arbitrary odd square lacking the packed exchanges. In a cyclic table, summing indices forbids every switch between distinct points of a part. The two thresholds concern uniform designs.